\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Standing data}
\newcommand{\st}{\operatorname{st}}
\newcommand{\en}{\operatorname{en}}
\begin{document}
\title[The degree pair $(56,140)$ in the plane Jacobian problem]{The degree pair $(56,140)$ in the plane Jacobian problem:\\ exclusion of the shape with starting corner $(7,21)$ and final corner $(13/7,3)$}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID: 0009-0009-1526-1178}
\date{20 November 2026}
\begin{abstract}
In the list of Guccione, Guccione, Horruitiner and Valqui of the possible shapes of a
counterexample to the plane Jacobian conjecture with degrees at most $150$, the family
$F_{11}$ contributes one shape: the standard $(2,5)$-pairs of degrees $(56,140)$ with starting
corner $(7,21)$ and final corner $(13/7,3)$. We show that no such pair exists, when it is
normalised as in Corollary 5.21 of Guccione--Guccione--Valqui. The two sides of the Newton
polygon are described by the results of Guccione--Guccione--Valqui; the left side is
reduced as in the treatment of the corner $(7,21)$ by the four authors for the degrees
$(56,84)$. In suitable polynomial coordinates the pair is then confined to an explicit
finite system of polynomial equations, which has no solution: a chain of linear
eliminations with rational coefficients leads to $840=0$. The eliminations are reproduced
by an ancillary script, which also confirms the result by a Gr\"obner basis computation. All statements are proved relative to the cited results. Nothing in
this note has been checked by a third party.
\end{abstract}
\maketitle

\section{Statement}
Throughout, $K$ is an algebraically closed field of characteristic zero, $L=K[x,y]$,
$[P,Q]=P_xQ_y-P_yQ_x$ and $(m,n)=(2,5)$. We use the notation of \cite{GGV1}: for a weight
$(\rho,\sigma)$, $v_{\rho,\sigma}$ is the weighted degree, $\ell_{\rho,\sigma}$ the leading form,
$\st_{\rho,\sigma}$ and $\en_{\rho,\sigma}$ its end points; $L^{(l)}=K[x^{\pm1/l},y]$.
\emph{Standard $(m,n)$-pairs}, their \emph{starting triple} and their \emph{regular corners}
are defined in \cite[Definitions 4.3, 6.2, 5.5]{GGV1}. Put $t:=x^2y^7$.

\begin{hypothesis}\label{data}
$(P,Q)$ is a standard $(2,5)$-pair in $L$ with $[P,Q]=J\in K^\times$, $\deg P=56$,
$\deg Q=140$, starting triple $\bigl((7,21),(1,0),(7,-2)\bigr)$, and
$(-1,1)<\operatorname{Succ}_P(1,0)<(-1,0)$ as in \cite[Corollary 5.21(4)]{GGV1}. Thus:
\begin{enumerate}[label=(D\arabic*),leftmargin=3em]
\item the support of $P$ lies in $\{(i,j):7i-2j\le 14\}$, that of $Q$ in $\{7i-2j\le 35\}$, and
\[
\ell_{7,-2}(P)=\lambda_P\bigl(x\,h(t)\bigr)^2,\qquad \ell_{7,-2}(Q)=\lambda_Q\bigl(x\,h(t)\bigr)^5,
\qquad \lambda_P,\lambda_Q\in K^\times,
\]
with $h\in K[t]$ monic of degree $3$, $h(0)\ne0$
\cite[Proposition 6.1, Theorem 7.6(2)]{GGV1}.
\end{enumerate}
\end{hypothesis}
\begin{theorem}\label{main}
There is no pair $(P,Q)$ as in Standing data~\ref{data}.
\end{theorem}
This is the shape of the family $F_{11}$ of \cite[Section 5]{GGV4} for $j=0$, the only member
of that family with degrees at most $150$ \cite[Section 6]{GGV4}. The first arXiv version of
\cite{GGHV3} listed this family among those discarded, assuming that two expressions for
the intersection number of a Jacobian pair coincide; the revised version (arXiv v2)
establishes only an inequality between them and no longer contains that list. To our knowledge the
shape has not been excluded elsewhere.

\section{The roots of $h$}
\begin{lemma}\label{roots}
In Standing data~\ref{data}, $h=(t-c)^3$ with $c\in K^\times$.
\end{lemma}
\begin{proof}
By \cite[Definition 6.2]{GGV1}, $((7,21),(7,-2))$ is a regular corner of the $(2,5)$-pair
$(P,Q)$ in $L^{(1)}$, with $\frac12\st_{7,-2}(P)=(1,0)$. In $\tilde z:=x^{2/7}y$ one has
$\ell_{7,-2}(P)=x^2p(\tilde z)$ with $p(\tilde z)=\lambda_Ph(\tilde z^7)^2$; the bracket of
$\ell_{7,-2}(P)$ and $\ell_{7,-2}(Q)$ vanishes, both being powers of $x\,h(t)$ up to constants,
$p$ has at least seven distinct roots and $v_{1,-1}(\st_{7,-2}(P))=v_{1,-1}(2,0)>0$. By \cite[Proposition 5.16]{GGV1} some root $\lambda\ne0$ of $p$ has
multiplicity at least $\frac ml\cdot\frac{a\rho+bl\sigma}{\rho+\sigma}=2\cdot\frac{49-42}{5}=\frac{14}5$
(the root can be taken different from $0$ because $p(0)\ne0$). A root of $h$ of multiplicity
$k$ gives roots of $p$ of multiplicity $2k$; so some root $c$ of $h$ has multiplicity
$k\ge2$, and by \cite[Proposition 5.18]{GGV1} some $(2,5)$-pair in $L^{(7)}$ has a regular
corner at $(1,0)+k(\frac27,1)$. For $k=2$ this point is $(11/7,2)$. By
\cite[Proposition 5.19]{GGV1} it would be the first entry of a regular corner of Case I or
of Case II (in the sense of \cite[Section 5, before Remark 5.9]{GGV1}). Case II requires
$\gcd(11,2)>1$ \cite[Proposition 5.14(4)]{GGV1}. In Case I, with direction $(\rho,\sigma)$,
\cite[Proposition 1.13, Corollary 5.7(2)]{GGV1} give
$2(\frac{11}7\rho+2\sigma)=\frac27(\rho+\sigma)$, that is $(\rho,\sigma)=(13,-10)$,
$v(P)=\frac67$, $v(Q)=\frac{15}7$; by \cite[Proposition 5.13]{GGV1} one of
$\frac{13}7\cdot2a'=\frac67$, $\frac{13}7k'=\frac{15}7$, $\frac{13}7k'=\frac67$ would have a
solution in positive integers, which is not the case. Hence $k=3$.
\end{proof}

\section{The left side}
\begin{lemma}\label{left}
There is $\gamma\in K$ such that
\[
\hat P(z,v):=P\bigl(zv^3+\gamma v^2,\,v^{-1}\bigr),\qquad \hat Q(z,v):=Q\bigl(zv^3+\gamma v^2,\,v^{-1}\bigr)
\]
are polynomials in $z,v$. Give $z$ the weight $1$ and $v$ the weight $2$. Then $\hat P$ has
weighted degree $14$ with top form $\lambda_P z^2(z^2-cv)^{6}$, $\hat Q$ has weighted degree
$35$ with top form $\lambda_Q z^5(z^2-cv)^{15}$, and
\[
\hat P_z\hat Q_v-\hat P_v\hat Q_z=-J\,v .
\]
\end{lemma}
\begin{proof}
This is the reduction of \cite[Section 4, Case $(7,21)$]{GGHV22}, stated there for
$(m,n)=(2,3)$; we give the argument in detail. Apply the flip $\psi_1$ of \cite[Section 8]{GGV1}, so
that the weight $(7,-2)$ becomes $(\rho_0,\sigma_0)=(-2,7)$, with $\st_{\rho_0,\sigma_0}=(42,14)$
and $\en_{\rho_0,\sigma_0}=(0,2)$ for the flipped $P$, and $\frac1m\st=\frac1n\st=(21,7)$. Let $F$
be the element of \cite[Theorem 2.6]{GGV1} for $(\rho_0,\sigma_0)$; then $v_{-2,7}(F)=5$. If
$\st(F)=(1,1)$ then $\en(F)\ne(1,1)$, since $F$ is not a monomial \cite[Remark 2.5]{GGV1}, so
$\en(F)\sim\en(P)\sim(0,1)$ and $\en(F)=(0,5/7)$, which is impossible; hence
$\st(F)\sim(21,7)$, so $\st(F)=(15,5)=\frac57(21,7)$ and $q=7$ in
\cite[Corollary 7.4]{GGV1}. That corollary applies to the flipped pair (its hypotheses hold
with $(a/l,b)=(21,7)$, and $\rho_0+\sigma_0>0$): for every weight between $(1,-3)$ and
$(\rho_0,\sigma_0)$ at which the pair has an edge, the edge form of $P$ is a power $R^{14}$.
In the original variables: for a weight $(-s,1)$ with $s<3$ carrying an edge with starting
point $(14,42)$, the form is $(xy^3-\gamma y^{3-s})^{14}$ up to a constant, so $s\in\mathbb Z$,
and $s\ge2$ by the condition on $\operatorname{Succ}_P(1,0)$; thus $s=2$. Here
$(14,42)=\en_{7,-2}(P)$ is the starting point of the edge at $\operatorname{Succ}_P(1,0)$,
because $\deg P=56=v_{1,1}(14,42)$. The translation $x\mapsto x+\gamma y^{-2}$ removes this
edge \cite[Proposition 3.9]{GGV1} (take $\gamma=0$ if there is no such edge). By
\cite[Proposition 3.9]{GGV1} the leading forms of the translated pair at the weights between
$(7,-2)$ and $(-2,1)$ are unchanged, and its $(-2,1)$-form is the monomial $x^{14}y^{42}$; so
an edge with starting point $(14,42)$ and $s<3$ could only occur for $2<s<3$. The same
corollary applies to the translated pair: it lies in $L^{(1)}$, the form
$\ell_{\rho_0,\sigma_0}$ and the degrees $v_{1,1}$, $v_{0,1}$ of the flipped pair are unchanged,
and so is $F$ (the element $G_0$ of \cite[Theorem 2.6]{GGV1} can be kept, and $(0,5/7)$ is
excluded in $L^{(1)}$ as well). Hence the form of such an edge would again be a power
$R^{14}$, with $R$ a $(-s,1)$-homogeneous element of $K[x,y^{\pm1}]$ whose only possible
monomials are $xy^3$ and $y^{3-s}$, which forces $s\in\mathbb Z$. So no edge with $s<3$ and
starting point $(14,42)$ remains. Since the weight $(-3,1)$ lies within a half-turn of $(7,-2)$,
the point $(14,42)$ is then still leading for $(-3,1)$
\cite[Remark 2.10, Proposition 3.7]{GGV1}; hence every monomial $x^iy^j$ of the translated
$P$ satisfies $j\le 3i$, that is, $x^iy^j=z^iv^{3i-j}$ is a monomial in $z=xy^3$, $v=y^{-1}$.
For every weight $(-s,1)$ with $s<3$ the values of $P$ and $Q$ are positive, since $(14,42)$
and $(35,105)$ remain in the supports and $v_{-s,1}(14,42)=14(3-s)$,
$v_{-s,1}(35,105)=35(3-s)$. At the weight $(-2,1)$, if $P$ has an edge there,
\cite[Proposition 7.3]{GGV1} with $T_0=Q$ gives $[\ell(Q),\ell(P)]=0$ and proportional values,
so $\ell(Q)\sim R^{35}$ and the same translation applies. For the translated pair and
$2\le s<3$, the leading forms commute by \cite[Proposition 1.13]{GGV1} (the sum of the values
exceeds $1-s$), so $\ell_{-s,1}(Q)$ is proportional to a power of the monomial
$\ell_{-s,1}(P)=x^{14}y^{42}$ \cite[Proposition 2.1(2)]{GGV1}, hence a monomial at a point
$(i,3i)$; by (D1) such a point of the support has $i\le35$, and $(35,105)$ is in the support,
so $\ell_{-s,1}(Q)$ is the monomial at $(35,105)$ and $j-si\le35(3-s)$ on the support of the
translated $Q$. Letting $s$ tend to $3$ gives $j\le3i$ there.

The translation replaces $x^iy^j$ by monomials $x^{i-r}y^{j-2r}$ of $(7,-2)$-weight
$7i-2j-3r$, so (D1) holds for the translated pair with the same leading forms. Since
$x^iy^j=z^iv^{3i-j}$ has $7i-2j=i+2(3i-j)$, the bound $7i-2j\le14$ is the weighted degree
bound, and for $x=zv^3$, $y=v^{-1}$ one has $t=z^2v^{-1}$ and, by Lemma~\ref{roots},
$x^2(t-c)^6=z^2(z^2-cv)^6$, which gives the top form; likewise for $Q$. The Jacobian follows
from $dx\wedge dy=-v\,dz\wedge dv$.
\end{proof}

\section{The right side}
Write $X:=x^{1/7}$, so that $L^{(7)}=K[X^{\pm1},y]$.
\begin{lemma}\label{corner}
There are $\lambda\in K^\times$ with $\lambda^7=c$ and $\lambda_3,\lambda_4\in K$ such that,
with
\[
Y:=\eta+\lambda X^{-2}+\lambda_3X^{-3}+\lambda_4X^{-4},\qquad
P_1(X,\eta):=P\bigl(X^7,Y\bigr),\qquad Q_1(X,\eta):=Q\bigl(X^7,Y\bigr),
\]
and with the weight $W(X^i\eta^j):=5i-21j$, every monomial of $P_1$ has $W\le4$ and every
monomial of $Q_1$ has $W\le10$. The monomials of $P_1$ with $W=4$ lie between $X^5\eta$ and
$X^{26}\eta^{6}$, both with non-zero coefficient; those of $Q_1$ with $W=10$ lie between $X^2$
and $X^{65}\eta^{15}$, both with non-zero coefficient.
\end{lemma}
\begin{proof}
By Lemma~\ref{roots} and its proof, every root $\lambda$ of $\tilde z^7=c$ has multiplicity
$6\ge\frac{14}5$ in $p$, and by \cite[Proposition 5.18]{GGV1} the automorphism
$\varphi(y)=y+\lambda x^{-2/7}$ gives a $(2,5)$-pair $(\varphi P,\varphi Q)$ in $L^{(7)}$ with a
regular corner at $A_1:=(1,0)+3(2/7,1)=(13/7,3)$, of direction $(\rho',\sigma')<(7,-2)$. We
follow this corner as in the proof of \cite[Proposition 5.19]{GGV1}. Case II is impossible,
because \cite[Proposition 5.14(4)]{GGV1} requires $\gcd(13,3)>1$; this holds at every step
below, since it depends only on the point $A_1$. In Case III,
\cite[Proposition 5.17]{GGV1} gives $\rho'\mid7$, hence $\rho'=7$ (no direction $(1,\sigma')$
is smaller than $(7,-2)$ in the interval of directions) and $\sigma'/\rho'=-j/7$ with
$3\le j\le6$, and the translation $y\mapsto y+\lambda'x^{-j/7}$ produces a $(2,5)$-pair in
$L^{(7)}$ with a regular corner at the same point $A_1$ and a smaller direction. After
finitely many steps Case I occurs, for a pair $(P_1,Q_1)$ and a direction $(\rho,\sigma)$.
There $v_{\rho,\sigma}(P_1)+v_{\rho,\sigma}(Q_1)=\rho+\sigma$ \cite[Proposition 1.13]{GGV1},
while $\en(P_1)=2A_1=\frac25\en(Q_1)$ \cite[Corollary 5.7(2)]{GGV1}. Hence
$2(\tfrac{13}{7}\rho+3\sigma)=\tfrac27(\rho+\sigma)$, that is $(\rho,\sigma)=(5,-3)$,
$v(P_1)=\frac47$, $v(Q_1)=\frac{10}7$. By \cite[Proposition 5.13]{GGV1} either
$\frac12\st(P_1)=(a'/7,0)$ with $a'\in\mathbb N$, which would give $\frac{10}7a'=\frac47$; or
$\{\st(P_1),\st(Q_1)\}=\{(k'/7,0),(1-k'/7,1)\}$ with $k'\in\mathbb N$. If
$\st(P_1)=(k'/7,0)$ then $5k'=4$; so $\st(Q_1)=(k'/7,0)$ with $5k'=10$, that is
$\st(Q_1)=(2/7,0)$ and $\st(P_1)=(5/7,1)$. The directions of the Case III steps lie strictly
between $(5,-3)$ and $(7,-2)$, so $j\in\{3,4\}$, each at most once. Finally
$7\,v_{5,-3}(x^{i/7}y^j)=5i-21j$, $\en(P_1)=(26/7,6)$ and $\en(Q_1)=(65/7,15)$.
\end{proof}

\section{Common coordinates}
Let $\mathcal A$ be the set of formal sums $\sum c_{ij}X^i\eta^j$ ($i\in\mathbb Z$,
$j\ge0$) such that, for every $r$, only finitely many terms have $W=5i-21j\ge r$. It is a
ring containing $K[X^{\pm1},\eta]$; for $f\ne0$ let $W(f)$ be the largest weight of its terms
and $\ell(f)$ the sum of the terms of that weight. Then $\ell(fg)=\ell(f)\ell(g)$ and
$W(fg)=W(f)+W(g)$, and $1+\varepsilon$ is invertible in $\mathcal A$ when $W(\varepsilon)<0$.
\begin{lemma}\label{coord}
Let $\gamma$, $\lambda,\lambda_3,\lambda_4$ be as in Lemmas~\ref{left} and~\ref{corner}, and put
\[
\zeta:=z^2-c\,v-\kappa_1z-\kappa_2,\qquad \kappa_1:=7\lambda^2\lambda_3,\quad
\kappa_2:=7\lambda^4(\lambda\lambda_4-\lambda_3^2).
\]
Then $K[z,v]=K[z,\zeta]$. Write $\hat P=\sum p_{ab}z^a\zeta^b$ and $\hat Q=\sum q_{ab}z^a\zeta^b$.
Then $p_{ab}\ne0$ implies $5a-b\le4$ and $a+2b\le14$; $q_{ab}\ne0$ implies $5a-b\le10$ and
$a+2b\le35$. Moreover $p_{1,1}$, $p_{2,6}$, $q_{2,0}$, $q_{5,15}$ are non-zero, and
\[
\hat P_z\hat Q_\zeta-\hat P_\zeta\hat Q_z=\frac{J}{c^2}\,\bigl(z^2-\kappa_1z-\kappa_2-\zeta\bigr).
\]
\end{lemma}
\begin{proof}
Since $c\ne0$, $v=(z^2-\kappa_1z-\kappa_2-\zeta)/c$, so $K[z,v]=K[z,\zeta]$; giving $\zeta$ the
weight $2$, this substitution does not increase the weighted degree of Lemma~\ref{left},
which gives $a+2b\le14$ and $a+2b\le35$, and the top form of $\hat P$ becomes
$\lambda_Pz^2\zeta^6$, that of $\hat Q$ becomes $\lambda_Qz^5\zeta^{15}$. In $\mathcal A$ the
element $Y$ of Lemma~\ref{corner} is $\lambda X^{-2}(1+\varepsilon)$ with $W(\varepsilon)<0$; it
is invertible. The assignment $v\mapsto Y^{-1}$, $z\mapsto X^7Y^3-\gamma Y$ defines a ring
morphism $K[z,v]\to\mathcal A$ which sends $\hat P$ to $P_1$ and $\hat Q$ to $Q_1$, because
$P(x,y)=\hat P\bigl((x-\gamma y^{-2})y^3,y^{-1}\bigr)$ in $K[x,y^{\pm1}]$. Expanding (ancillary
script), the image of $z$ has $W=5$ and leading term $\lambda^3X$, and the image of $\zeta$
has $W=-1$ and leading term $7\lambda^5\eta X^4$: the terms of weights $10$, $5$, $0$ cancel
by the choice of $c=\lambda^7$, $\kappa_1$, $\kappa_2$. Hence the image of $z^a\zeta^b$ has
leading term a non-zero multiple of $\eta^bX^{a+4b}$, of weight $5a-b$, and these monomials
are distinct for distinct $(a,b)$. Therefore, for a non-zero polynomial,
$W\bigl(\sum c_{ab}z^a\zeta^b\bigr)=\max\{5a-b:c_{ab}\ne0\}$, and its leading part is the
image of the corresponding terms. Lemma~\ref{corner} gives the values $4$ and $10$ for the images of $\hat P$ and $\hat Q$; the
monomials $X^5\eta$, $X^{26}\eta^6$, $X^2$, $X^{65}\eta^{15}$ correspond to $z\zeta$, $z^2\zeta^6$,
$z^2$, $z^5\zeta^{15}$. Finally $dz\wedge d\zeta=-c\,dz\wedge dv$, so the bracket in $(z,\zeta)$
is $-\frac1c$ times the bracket in $(z,v)$, which is $-Jv$ by Lemma~\ref{left}.
\end{proof}

\section{The finite system}
Writing again $z$ for $z-\kappa_1/2$ (this replaces $\kappa_1$ by $0$, changes $\kappa_2$, and
preserves all the statements of Lemma~\ref{coord}, the leading terms of the images and the
weighted degrees being unchanged), a pair as in the
standing data yields a solution of the following system, in which $s$ stands for $\zeta$.
\begin{enumerate}[label=(S\arabic*),leftmargin=3em]
\item $\hat P=\sum p_{ab}z^as^b$ with $a,b\ge0$, $a+2b\le14$, $5a-b\le4$;
$\hat Q=\sum q_{ab}z^as^b$ with $a,b\ge0$, $a+2b\le35$, $5a-b\le10$; and
$p_{1,1}\,p_{2,6}\,q_{5,15}\ne0$.
\item $\hat P_z\hat Q_s-\hat P_s\hat Q_z=J'\,(z^2-\kappa-s)$ with $J'\in K^\times$, $\kappa\in K$.
\end{enumerate}
In (S1), $\hat P$ has $15$ possible monomials and $\hat Q$ has $72$. The system is
deliberately weaker than what is known: the top forms of Lemma~\ref{left} and the fact that
$P$ and $Q$ are polynomials in $y$ give further restrictions, which are not needed.
\begin{lemma}\label{normal}
If \textup{(S1)--(S2)} has a solution, it has one with
$p_{1,1}=p_{2,6}=q_{5,15}=1$ and $p_{0,0}=q_{0,0}=q_{4,12}=q_{2,6}=0$. For such a solution
$q_{2,0}=\frac5{16}$, $q_{3,5}=\frac{15}8$, $q_{4,10}=\frac52$ and $J'=-\frac58$.
\end{lemma}
\begin{proof}
The system is preserved by
$(\hat P,\hat Q)\mapsto(\alpha\hat P(\mu z,\mu^2s),\beta\hat Q(\mu z,\mu^2s))$, with $\kappa$
replaced by $\kappa/\mu^2$ and $J'$ by $\alpha\beta\mu^5J'$; it multiplies $p_{1,1}$ by
$\alpha\mu^3$, $p_{2,6}$ by $\alpha\mu^{14}$ and $q_{5,15}$ by $\beta\mu^{35}$, so we may assume
that these three coefficients are $1$. The system is also preserved by adding constants to
$\hat P$ and $\hat Q$, and by $\hat Q\mapsto\hat Q+\alpha'\hat P^2+\beta'\hat P$, since the
monomials of $\hat P^2$ satisfy $a+2b\le28$ and $5a-b\le8$; the coefficient of $z^4s^{12}$ in
$\hat P^2$ is $p_{2,6}^2=1$ and $\hat P$ has no such monomial, and the coefficient of $z^2s^6$
in $\hat P$ is $1$; so $\alpha'$ and then $\beta'$ can be chosen to obtain
$q_{4,12}=q_{2,6}=0$. These operations do not change the terms with $5a-b=10$ of $\hat Q$.
The terms of (S2) with $5a-b=10$ read
$\{z s+z^2s^6,\ q_{2,0}z^2+q_{3,5}z^3s^5+q_{4,10}z^4s^{10}+z^5s^{15}\}=J'z^2$, where
$\{f,g\}=f_zg_s-f_sg_z$, because the bracket of $z^as^b$ and $z^{a'}s^{b'}$ is a multiple of
$z^{a+a'-1}s^{b+b'-1}$, on which $5a-b$ takes the value of the sum minus $4$. This equation has
the unique solution stated (ancillary script).
\end{proof}
\begin{proposition}\label{nosol}
The system \textup{(S1)--(S2)}, normalised as in Lemma~\ref{normal}, has no solution.
\end{proposition}
\begin{proof}
Call the terms with $5a-b=4-k$ the \emph{layer $k$} of $\hat P$ and those with $5a-b=10-k$
the layer $k$ of $\hat Q$; put $J'$ in layer $0$ and $\kappa$ in layer $10$. The bracket of a
term of layer $i$ of $\hat P$ with a term of layer $j$ of $\hat Q$ is a monomial $z^as^b$
with $5a-b=10-(i+j)$, and $z^2$, $1$, $s$ have $5a-b=10,0,-1$. So the coefficients of the
monomials with $5a-b=10-k$ in (S2) form, once the layers $<k$ are known, a system of linear
equations in the unknowns of layer $k$, with a matrix of rational numbers (the brackets
with the normalised layers of order $0$).

\emph{Step 1.} Solving these linear systems for $k=0,1,\dots,11$ with exact rational
arithmetic (ancillary script; they are all solvable, and leave the four coefficients
$q_{4,14}$, $q_{4,15}$, $q_{3,13}$, $q_{3,15}$ free) one finds, independently of the free
coefficients,
\[
p_{0,7}=-4,\qquad q_{3,16}=-10 .
\]
The term $-J's$ of (S2) enters at $k=11$.

\emph{Step 2.} The only monomials of $\hat P$ with $a+2b=14$ are $z^2s^6$ and $s^7$, and
those of $\hat Q$ with $a+2b=35$ are $z^5s^{15}$, $z^3s^{16}$, $zs^{17}$. Hence the coefficients
of $z^2s^{22}$ and of $s^{23}$ in (S2) are
\[
-21\,p_{0,7}\,q_{3,16}+28\,q_{1,17}=0,\qquad -7\,p_{0,7}\,q_{1,17}=0 .
\]
With the values of Step 1 the first gives $q_{1,17}=30$, and the second becomes $840=0$.
\end{proof}
As an independent confirmation, the $104$ equations of the normalised system (in $82$
unknowns: the remaining $12$ coefficients of $\hat P$, the remaining $68$ coefficients of
$\hat Q$, $\kappa$ and $J'$) generate the unit ideal of the polynomial ring over $\mathbb Q$:
the reduced Gr\"obner basis computed by Singular \cite{Singular} is $\{1\}$ (optional step
of the ancillary script, which writes the input file).

\begin{proof}[Proof of Theorem~\ref{main}]
A pair as in the standing data gives a solution of (S1)--(S2) by
Lemmas~\ref{roots}--\ref{coord}, hence a normalised one by Lemma~\ref{normal}, contradicting
Proposition~\ref{nosol}.
\end{proof}

\section{Scope}
\begin{itemize}[leftmargin=2em]
\item \textbf{Proved here, relative to the cited results:} the reduction of
Theorem~\ref{main} to Proposition~\ref{nosol} (Lemmas~\ref{roots}--\ref{normal}). The inputs
are (D1), which rests on \cite[Proposition 6.1, Theorem 7.6(2), Remark 3.1]{GGV1}, and
\cite[Definition 6.2, Theorem 2.6, Remarks 2.5, 2.10, Corollaries 5.7, 7.4, Propositions 1.13,
2.1, 3.7, 3.9, 5.13, 5.14, 5.16, 5.17, 5.18, 5.19, 7.3]{GGV1}, as indicated. The condition on
$\operatorname{Succ}_P(1,0)$ in the standing data is the one of
\cite[Corollary 5.21(4)]{GGV1}, which is established there for the standard pairs attached
to a minimal counterexample; the theorem is stated under this condition.
\item \textbf{Verified by exact computation:} Step 1 of Proposition~\ref{nosol} (linear
systems over $\mathbb Q$, SymPy) and its confirmation by a Gr\"obner basis (Singular); the
equation of order $0$ in Lemma~\ref{normal}; the arithmetic of Lemmas~\ref{roots}
and~\ref{corner}; the leading terms in Lemma~\ref{coord} (ancillary file
\texttt{verify\_56\_140.py} in the folder \texttt{anc}). The contradiction uses the term $s$
on the right-hand side of (S2), that is, the Jacobian $-Jv$ of Lemma~\ref{left}.
\item \textbf{Not claimed:} a statement on the plane Jacobian conjecture itself; on the
other members of the family $F_{11}$ or on the families $F_9$, $F_{10}$ with the same
starting corner; a new bound on the degree of a counterexample (see \cite{GGHV22} for the
one obtained by the four authors). The same shape with $P$ and $Q$ exchanged is covered by
exchanging them. The completeness of the list of \cite{GGV4} is not re-examined.
\item \cite[Proposition 7.3 and Corollary 7.4]{GGV1}, on which Lemma~\ref{left} rests, are
stated in \cite{GGV1} with the indication that their proofs mimic those of Proposition 7.1
and Corollary 7.2; they are applied here to a Laurent translate, as in
\cite[Section 8]{GGV1} and \cite{GGHV22}. The references \cite{GGV4} and \cite{GGHV22} are
arXiv preprints.
\item The argument has been prepared by the author with AI assistance (Claude, Anthropic).
Nothing in this note has been checked by a third party; it has not been validated by
professionals.
\end{itemize}

\end{document}